\documentclass[11pt,a4paper]{amsart}
\newcommand{\topic}{Combinatorial Soundness}
\newcommand{\romanid}{I}
\newcommand{\papertitle}{Locality-Preserving Quantum Gap Amplification with Combinatorial Soundness}
\usepackage{amssymb,mathtools}
\ifdefined\pdfglyphtounicode
  \input{glyphtounicode-cmr.tex}
\fi
\usepackage{microtype,booktabs,tabularx,capt-of,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={\papertitle},pdfauthor={Leoveanu-Condrei Claudiu},
  pdfsubject={Gap amplification for local Hamiltonians: \topic},
  pdfdisplaydoctitle=true
}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\calclayout
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\proofref}[1]{\unskip\enspace{\normalfont\small\hyperref[#1]{\mbox{(Proof, p.~\pageref*{#1}.)}}}}

\newcommand{\id}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\definecolor{ink}{HTML}{182D40}
\definecolor{sea}{HTML}{006660}
\definecolor{rust}{HTML}{9A401B}
\definecolor{slate}{HTML}{42586A}
\colorlet{leftface}{sea}
\colorlet{rightface}{rust}
\newcommand{\platehead}[2]{%
  \clearpage\pdfbookmark[2]{#2}{#1}
  \noindent{\sffamily\bfseries\small\color{sea}PROOF MAP\hfill\romanid\enspace/\enspace\MakeUppercase{\topic}}\par
  \vspace{4pt}\noindent{\Large\bfseries\color{ink}#2}\par\medskip}
\newcommand{\applink}[1]{\hyperref[#1]{\textsf{\bfseries\ref*{#1}}\,\textsf{p.\,\pageref*{#1}}}}
\newenvironment{mapindex}{\par\medskip\noindent
  \begin{minipage}{\linewidth}\small\sffamily
  \color{ink}\renewcommand{\arraystretch}{1.13}
  \begin{tabular*}{\linewidth}{@{}p{.115\linewidth}@{\extracolsep{\fill}}lp{.115\linewidth}l@{}}
  \toprule
  \multicolumn{4}{@{}l}{\textbf{Technical appendices}}\\[2pt]}
  {\bottomrule\end{tabular*}\end{minipage}}
\tikzset{
  route/.style={-{Stealth[length=2.2mm]},line width=.85pt,draw=ink!75},
  note/.style={font=\small\sffamily,align=center,text=ink},
  labeltext/.style={font=\small\sffamily\bfseries,text=ink,align=center},
  branch/.style={draw=sea!45,fill=sea!4,inner sep=5pt,align=center,
    text width=6.55cm,font=\small,text=ink},
  wide/.style={branch,text width=14.05cm},
  charge/.style={draw=rust!55,fill=rust!4}
}
\newcommand{\Hin}{H_{\mathrm{sum}}}
\newcommand{\Hout}{K}
\newcommand{\Hact}{H_{\mathrm{act,sum}}}
\newcommand{\checks}{\mathcal Q}
\newcommand{\wt}{v_{\checks}}
\newcommand{\capval}{\varepsilon_0}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\loc}[1]{h_{#1}^{\mathrm{loc}}}
\newcommand{\var}{\operatorname{Var}}

\title[Quantum gap amplification with combinatorial soundness]{%
  Locality-Preserving Quantum Gap Amplification\\
  with Combinatorial Soundness}
\author{Leoveanu-Condrei Claudiu}
\date{}
\thanks{\copyright\ 2026 Leoveanu-Condrei Claudiu. Article and figures:
  \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}

\begin{document}
\pdfbookmark[0]{\papertitle}{title}
\begin{abstract}
For a bounded-degree local projector Hamiltonian on $n$ qubits with ground
energy per term $u$, we construct two-local checks of overlap degree at most
$38$ on at most $10n$ sites of dimension $\exp(O(\log^2 n))$. Zero energy
is preserved. Every output state violates weight at least
$\min\{g\,u(\log n)^\alpha,\capval\}$ for positive constants $g,\alpha,\capval$.
The bound also holds with the minimum input violated weight in place of $u$.
At low violated weight, swap symmetries on a large component yield one
quantum witness. An expander walk bounds its violations. The reduction
runs in polynomial time with compact descriptions.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

Suppose a verifier can bring the qubits $A,B$ together to test one constraint
and $B,C$ together to test another. What certifies that the two appearances
of $B$ belong to the same witness? Agreement on the density matrix of $B$
does not suffice. Two proposed Bell pairs on $AB$ and $BC$ have identical
marginals on $B$, yet no state realizes both: purity of the first pair
forces it to factor from $C$.

In classical gap amplification, one new constraint can inspect many parts of
an assignment and reject if any local condition fails~\cite{dinur}. For
a quantum analogue we distribute shares of each qubit among sites. We let
the tests rearrange them, but require every permitted rearrangement to fix
the state. This symmetry will identify entire columns of complex amplitudes
across different tests, even when the data are not an encoding of any state.

The conclusion depends on what counts as a violation. Give equal weight to
two rank-one qubit projectors $P,Q$ whose kernel lines meet at angle
$0<\theta\le\pi/2$. Every state has positive rejection probability for at least
one test. A vector on either line violates exactly half the weight, whereas
the bisector minimizes the average rejection probability.

\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth]
  \begin{scope}[shift={(0,0.28)}]
    \fill[ink!5] (0,0) -- (0:1.55) arc (0:34:1.55) -- cycle;
    \draw[leftface,line width=1pt] (-.45,0) -- (4.28,0) node[right] {$\ker P$};
    \draw[rightface,line width=1pt] (214:.45) -- (34:4.15) node[right] {$\ker Q$};
    \draw[ink,->,line width=.95pt] (0,0) -- (17:3.85) node[right] {$\psi_*$};
    \draw[ink!70] (0:1.55) arc (0:34:1.55);
    \node[fill=white,inner sep=1pt] at (17:1.55) {$\theta$};
    \fill[ink] (0,0) circle (1.45pt);
  \end{scope}
  \begin{scope}[shift={(7.28,0)},x=5.1cm,y=4.4cm]
    \draw[->,ink] (-.04,0) -- (1.12,0) node[right] {$\theta$};
    \draw[->,ink] (0,-.045) -- (0,.67);
    \node[below left] at (0,0) {$0$};
    \draw[ink!45,densely dotted] (1,0) node[below,ink] {$\pi/2$} -- (1,.5);
    \node[left] at (0,.5) {$1/2$};
    \draw[rightface,line width=1.1pt] (0,.5) -- (1,.5);
    \node[rightface,above] at (.55,.5) {minimum violated weight};
    \draw[ink,line width=1pt,domain=0:1,samples=60] plot (\x,{sin(45*\x)^2});
    \node[ink,anchor=west] at (.03,.27) {ground energy};
    \filldraw[fill=white,draw=rightface,line width=.9pt] (0,.5) circle (2pt);
    \fill[ink] (0,0) circle (1.8pt) (1,.5) circle (1.8pt);
  \end{scope}
\end{tikzpicture}\space\space
\captionof{figure}{A discontinuity at $\theta=0$. The minimum violated weight jumps
from zero to $1/2$; the ground energy $\sin^2(\theta/2)$ varies continuously
(Appendix~\ref{app:angle}). The two curves minimize over the same unit sphere.}
\label{fig:kernels}
\end{center}

Our hypothesis concerns input energy. Our conclusion counts output checks
with \emph{any} positive rejection. Removing those checks leaves exact
kernel equations. They will hold even on a component of the state whose
probability is arbitrarily small.
\clearpage
\section{Main theorem and prior work}\label{sec:result}

\begin{definition}[Input]\label{def:input}
Fix nonnegative integers $k,\Delta$ and a description language $\Gamma$.
An input on $n\ge3$ qubits is a list of $M\ge1$ projector occurrences. Each specifies
an ordered tuple $S_i$ of at most $k$ distinct qubits and a local orthogonal projector
$\loc i$ on them. Its extension by identity is $h_i$. At most $\Delta$ \emph{other}
occurrences meet its tuple. Set
\[
  H=\frac1M\sum_{i=1}^{M}h_i,\qquad
  u=\lambda_{\min}(H),\qquad \Hin=MH.
\]
\end{definition}

Terms may repeat and need not commute. An arity-zero term is the scalar zero
or one. The degree bound counts overlaps of declared supports, even if a matrix
acts trivially on some of its declared wires.

\begin{definition}[Output and violation]\label{def:output}
An ensemble $\checks$ on $V$ sites of common dimension $q\ge2$ consists of
projector occurrences $P_r$ with nonnegative weights $w_r$ summing to one.
For a unit vector $\psi\in(\C^q)^{\otimes V}$ write
\[
 \Hout=\sum_r w_rP_r,\qquad
 \wt(\psi)=\sum_{r:P_r\psi\ne0}w_r .
\]
Combinatorial soundness at level $\eta$ means $\wt(\psi)\ge\eta$ for every such $\psi$.
\end{definition}
For comparison, $\langle\psi,\Hout\psi\rangle=\sum_r w_r\norm{P_r\psi}^2\le\wt(\psi)$.
Unlike energy, violated weight depends on the decomposition. The equally
weighted pairs $(\ket0\bra0,\ket1\bra1)$ and $(\id,0)$ both average to $\id/2$,
but on $\ket+=(\ket0+\ket1)/\sqrt2$ they give violated weights $1$ and $1/2$.

\begin{definition}[Descriptions]\label{def:syntax}
For positive arity, $\Gamma$ recognizes legal bit strings in polynomial time and
assigns an exact projector to each legal string of that arity. Each positive-arity
term is specified by such a string. The reduction reads
a binary encoding of the input and writes a compact specification: literal words,
integer tables and instructions for assembling checks. Its cost is polynomial
bit-work in the input length, in the model of \S\ref{app:clock}. The precise input
and output formats are in \S\ref{app:wire}.
\end{definition}

\begin{theorem}[Swap sampler]\label{thm:main}
For fixed $k,\Delta,\Gamma$, one polynomial-time algorithm transforms every
input above into a specification decoding to checks on at most $10n$ sites,
of arity at most two and overlap degree at most $38$, with
$\log q\le[5000(k+2)+\Delta+5](\log n)^2$. If $u=0$, then
$\lambda_{\min}(\Hout)=0$. If $u>0$, every unit output state $\psi$ satisfies
\[
 \wt(\psi)\ \ge\ \min\{g\,u(\log n)^\alpha,\capval\},
 \qquad
 \alpha=\frac{\log(32/31)}{8\log 2},\qquad \capval=\frac{1}{25344},
\]
where $g=(31/32)^2/(811008\max(1,k)(\Delta+1))$.\proofref{app:assembly}
\end{theorem}

Logarithms without a subscript are natural. The algorithm uses neither
$u$ nor a witness. The proof counts violations before it estimates energy.

\begin{corollary}[Amplification of violated weight]\label{cor:violations}
Let $\nu_{\rm in}=\min_{\norm{\xi}=1} M^{-1}\bigl|\{i:h_i\xi\ne0\}\bigr|$.
For the same reduction and constants as in Theorem~\ref{thm:main}, every
unit output state $\psi$ satisfies
\[
  \wt(\psi)\ge\min\{g\,\nu_{\rm in}(\log n)^\alpha,\capval\}.
\]
\proofref{app:violations}
\end{corollary}

For every unit $\xi$ we have $\norm{h_i\xi}^2\le\ind{h_i\xi\ne0}$,
so $u\le\nu_{\rm in}$. Add idle qubits to the pair in Figure~\ref{fig:kernels}.
As $\theta\to0$ through positive angles, $u=\sin^2(\theta/2)\to0$,
whereas $\nu_{\rm in}=1/2$. At fixed $n$ the corollary gives a positive bound independent of $\theta$.

\subsection{Comparison with earlier work}\label{sec:comparison}

Bafna, Nguyen and Zhang (BNZ) formulated the quantitative combinatorial
amplification target and obtained it through fault-tolerant distributed
computation and a circuit-to-Hamiltonian construction~\cite[Theorem~9.3]{bnz}.
The swap sampler instead places the input projector inside a local,
controlled readout. In the soundness proof, swap symmetry brings the required
shares to the readout without changing the state.

\begin{table}[!htb]
\caption{Bounds for combinatorial amplification. The BNZ regimes meet at the
scale $1/\log n$ of the amplified gap.}
\label{tab:prior}
\small
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\linewidth}{@{}lYY@{}}
\toprule
 & BNZ, Theorem 9.3 & Theorem~\ref{thm:main} \\
\midrule
Output & Two-local, $O(n)$ sites & Two-local, at most $10n$ sites \\
Zero input energy & At most $2^{-\mathrm{polylog}(n)}$; zero for commuting input & Zero, including noncommuting input \\
Cap & Inverse polynomial in $\log\log\log n$; constant under Assumption 4.2 with good parameters & Constant, without a code hypothesis \\
Degree and $\log q$ & Polylogarithmic at low gap; $2^{\mathrm{polyloglog}(n)}$ at high gap & Degree at most $38$; $\log q=O(\log^2 n)$ in both regimes \\
\bottomrule
\end{tabularx}
\end{table}

\Needspace{6\baselineskip}
BNZ use a fixed set of constant-bit projectors for noncommuting inputs
\cite[\S9]{bnz}. Our description language can be infinite; the output retains
the interpretation of its words. Their good-code hypothesis includes a
single-shot decoder and a constant-depth error suppressor. These are
algorithmic requirements beyond the rate, distance and test soundness
parameters of a code~\cite[Theorem~4.14]{gj}.

A different tradeoff occurs in the derandomised tensor product of Bergamaschi,
Metger, Vidick and Zhang~\cite[Definition~1.6 and Theorem~1.2]{bmvz}. For a
weighted average of commuting layers, their $2t$-fold product amplifies
the lowest eigenvalue and increases locality from $k$ to $2tk$.
Here the dimension grows while the output tests remain two-local.
The distinction between the two conclusions matters for the quantum PCP
conjecture, whose promise concerns energy~\cite[Conjecture~1.3]{aav}.

\section{Technical overview: a common witness}\label{sec:witness}

At low violated weight, most sites lie in a component where permuting
slots preserves amplitudes. Fixing one nonzero coefficient and varying
only the decoded logical bits gives a common witness. An expander walk
limits how many qubits lose too many shares outside the component, and
hence how many terms can reject that witness.

To isolate the role of symmetry, suppose for a moment that a site can
already read $AB$ and has a selector with two values. In these coordinates
write the state as $\ket0\ket{\xi_0}+\ket1\ket{\xi_1}$, leaving normalization
implicit. The projector onto the selector's minus state
$(\ket0-\ket1)/\sqrt2$ and a controlled readout impose
\[
  \xi_0=\xi_1,\qquad
  (\ket1\bra1\otimes h_{AB})\bigl(\ket0\ket{\xi_0}+\ket1\ket{\xi_1}\bigr)=0 .
\]
Thus $h_{AB}$ kills the common vector even though it was applied only in
one branch. The same calculation works for any number of selector values.

If the site lacks a share of $B$ or $C$, slot swaps can bring an
available share to it. The common witness lemma tracks the same
coefficient through different placements (Figure~\ref{fig:map}).\space\space
\platehead{proofmap}{The swap sampler: construction and proof}
\noindent A share has a permanent \emph{address} and a movable \emph{slot}.
The index walk chooses the address. The host graph controls which slots can be exchanged.
\par\medskip
\noindent\makebox[\linewidth]{%
\begin{tikzpicture}[x=1cm,y=-1cm]
\node[wide] (in) at (7.4,.65)
  {\textsf{\textbf{Input}}\quad $M$ projectors on $n$ qubits,\quad
   $u=\lambda_{\min}(\sum_ih_i)/M$\\[2pt]
   Compress to $a$ active wires and pad to $N\le4kM$ indices.};
\node[branch] (scatter) at (3.68,2.95)
  {\textsf{\textbf{Index walk}\quad\S\ref{sec:lanes}}\\[3pt]
   Encode each wire in $\ell=16^p$ shares.\\
   Send share $w$ of $r$ to $(\pi_w(r),w)$.\\
   Any $3\ell/4$ shares recover the bit.};
\node[branch] (host) at (11.12,2.95)
  {\textsf{\textbf{Host graph}\quad\S\ref{sec:tests}}\\[3pt]
   Pack addressed data into $b$ slots per site.\\
   Rotations and edge swaps move slots;\\
   a selector requests a term and its masks.};
\draw[route] (in.south -| scatter) -- (scatter);
\draw[route] (in.south -| host) -- (host);
\node[wide] (test) at (7.4,5.25)
  {\textsf{\textbf{Local checks}}\quad $12$ per site, weight $1/(12V)$ each\\[3pt]
  Symmetry and distinct addresses allow a term to be gathered at one site.
  The readout applies its projector after reversible decoding.};
\draw[route] (scatter) -- (test.north -| scatter);
\draw[route] (host) -- (test.north -| host);
\node[branch,minimum height=2.1cm] (yes) at (3.68,7.92)
  {\textsf{\textbf{Completeness}\quad\S\ref{sec:complete}}\\[3pt]
   $u=0$: superpose all placements.\\
   Decoding leaves the same environment\\
   for both bits, so every readout passes.};
\node[branch,charge,minimum height=2.1cm] (no) at (11.12,7.92)
  {\textsf{\textbf{Soundness}\quad\S\ref{sec:loss}}\\[3pt]
  $\eps=\wt(\psi)<\capval$: remove sites\\
  touched by violations. The largest intact\\
  component loses at most $792\eps V$ sites.};
\draw[route] (test.south -| yes) -- (yes);
\draw[route] (test.south -| no) -- (no);
\node[note,sea] at (3.68,9.42) {$\lambda_{\min}(\Hout)=0$};
\draw[route,sea] (yes.south) -- (3.68,9.16);
\coordinate (fork) at (11.12,9.98);
\draw[ink!70,thick] (no.south)--(fork);
\fill[ink] (fork) circle (1.7pt);
\node[branch,minimum height=2.15cm] (wit) at (3.68,11.57)
  {\textsf{\textbf{Exact symmetry}\quad\S\ref{sec:before}}\\[3pt]
  Fix one configuration and all masks.\\
  Swaps identify a single $\varphi\ne0$ with\\
  $h_i\varphi=0$ for every accessible term.};
\node[branch,charge,minimum height=2.15cm] (miss) at (11.12,11.57)
  {\textsf{\textbf{Variance contraction}\quad\S\ref{sec:variance}}\\[3pt]
  Missing addresses: $|T|/N\le3168\eps$.\\
  Inaccessible indices $I$ satisfy\\
  $|I|\le64(31/32)^{2p}|T|$.};
\draw[route] (fork) -| (wit.north);
\draw[route] (fork) -- (miss.north);
\node[wide] (out) at (7.4,14.05)
  {\textsf{\textbf{Counting violations}\quad\S\ref{sec:return}, \S\ref{app:violations}}\qquad
  $Mu\le M\nu_{\rm in}\le(\Delta+1)|I|$\\[3pt]
  Only terms touching $I$ can reject the witness. Hence
  $\nu_{\rm in}\le811008\,k(\Delta+1)(31/32)^{2p}\eps$.};
\draw[route] (wit.south) -- (out.north -| wit);
\draw[route] (miss.south) -- (out.north -| miss);
\end{tikzpicture}}
\begingroup\captionof{figure}{Witness extraction and sampling use the same intact component
and the same configuration. At fixed missing fraction $|T|/N$, increasing
$p$ reduces the upper bound on $|I|/N$ through the factor $(31/32)^{2p}$.}
\label{fig:map}\par\endgroup
\begin{mapindex}
\applink{app:geometry}& Walk and sampling &\applink{app:extraction}& Witness extraction\\
\applink{app:shares}& Erasure recovery &\applink{app:soundness}& Counting and gain\\
\applink{app:checks}& Local matrices &\applink{app:generation}& Resources and generation\\
\applink{app:honest}& Exact completeness &&\\
\end{mapindex}
\clearpage

\subsection{Two overlapping constraints}\label{sec:faces}

Return to $AB$ and $BC$. On either pair let the reject projector be
$\ket{\beta}\bra{\beta}$ with
$\ket{\beta}=(\ket{01}+\ket{10})/\sqrt2$. Consider the unnormalized witness
\[
           \ket{\varphi}=\ket{100}-\ket{010}+\ket{001}.
\]
Write $B_x(abc)$ for the physical configuration representing $abc$ in
a fixed choice of decoded coordinates, constructed in \S\ref{sec:before}.
The entries in Figure~\ref{fig:faces} are in units of one common nonzero
amplitude. The minus sign cancels the amplitude of $100$ on $AB$;
on $BC$ it cancels the amplitude of $001$. Read the pair in the order
$00,01,10,11$. The entry that effects both cancellations changes rows.

\begin{center}
\begin{tikzpicture}[x=1cm,y=-1cm]
\node[labeltext] at (7.3,0) {One amplitude function\quad $\varphi(abc)=\psi(B_x(abc))$};
\foreach \z/\j/\val in {000/0/0,001/1/+1,010/2/-1,011/3/0,100/4/+1,101/5/0,110/6/0,111/7/0}{
  \node[note] at (1.7+\j*1.6,.64) {$\z$};
  \draw[ink!40] (.9+\j*1.6,.98) rectangle (2.5+\j*1.6,1.73);
  \ifnum\j=2\relax\else\node[note] at (1.7+\j*1.6,1.35) {$\val$};\fi
}
\fill[sea!13] (4.11,.99) rectangle (5.69,1.72);
\node[sea] at (4.9,1.35) {$\boldsymbol{-1}$};

\draw[route,sea] (4.9,1.75) -- (4.9,2.02) -| (3.55,2.57);
\draw[route,sea] (4.9,2.02) -| (11.05,2.57);
\fill[sea] (4.9,2.02) circle(1.7pt);
\node[labeltext] at (3.55,2.90) {Gather $A,B$ \quad fix $c=0$};
\node[labeltext] at (11.05,2.90) {Gather $B,C$ \quad fix $a=0$};
\foreach \x in {0,7.5}{
  \node[note,slate] at (\x+1.65,3.54) {pair};
  \node[note,slate] at (\x+3.55,3.54) {index};
  \node[note,slate] at (\x+5.25,3.54) {entry};
  \draw[ink!35] (\x+.55,3.86)--(\x+6.6,3.86);
  \draw[rust,thick] (\x+5.92,4.92)--(\x+6.08,4.92)--(\x+6.08,5.61)--(\x+5.92,5.61);
  \node[rust,anchor=west] at (\x+6.04,5.27) {$0$};
}
\fill[sea!10] (.62,4.62) rectangle (5.84,5.22);
\fill[sea!10] (8.12,5.31) rectangle (13.34,5.91);
\foreach \i/\pair/\l/\r/\a/\b in {0/00/000/000/0/0,1/01/010/001/-1/+1,2/10/100/010/+1/-1,3/11/110/011/0/0}{
  \foreach \x in {1.65,9.15}\node[note] at (\x,4.23+\i*.69) {$\pair$};
  \node[note] at (3.55,4.23+\i*.69) {$\l$};
  \node[note] at (11.05,4.23+\i*.69) {$\r$};
  \node[note] at (5.25,4.23+\i*.69) {$\a$};
  \node[note] at (12.75,4.23+\i*.69) {$\b$};
}
\node[rust] at (3.55,7.04) {$\varphi_{010}+\varphi_{100}=0$};
\node[rust] at (11.05,7.04) {$\varphi_{001}+\varphi_{010}=0$};
\end{tikzpicture}\space\space
\captionof{figure}{Two tests of one witness. In each column the bracket adds the
entries on $01$ and $10$. The highlighted entry is a single coefficient
$\psi(B_x(010))$ up to the common scale, even though different permutations gather the two pairs.
For $c=1$ on the left and $a=1$ on the right, only the $00$ entry survives.}
\label{fig:faces}
\end{center}

Changing the sign of $\varphi_{010}$ leaves every computational basis
probability unchanged and spoils both equations. A soundness proof must
therefore preserve relative phases, not merely the set of occupied strings.

For an ordered tuple $S$ of distinct qubits, let $z[S\gets y]$ replace
the bits of $z$ on $S$, in order, by $y$. For a term on $S_i$, fixing the
other bits gives one column. The full equation $h_i\varphi=0$ says
\begin{equation}\label{eq:column}
 \loc i\,\bigl(\varphi(z[S_i\gets y])\bigr)_{y\in\{0,1\}^{|S_i|}}=0
 \qquad\text{for every }z .
\end{equation}
The task is to extract the function $\varphi$ from a physical state $\psi$
\emph{before} $i$ is specified.

\subsection{A fixed choice of decoded coordinates}\label{sec:before}

Call a qubit active if some positive-arity term mentions it. The construction
assigns each active qubit $\ell$ labelled shares. Each share belongs to a lane
within an addressed slot. Slots move whole; a selector at a site specifies
which term and which sets of lanes (masks) to read.

Given a unit output vector $\psi$, mark every site touched by a violated
check. On a connected component $U$ of at least two unmarked sites the
remaining checks enforce two invariances: we may permute the slots of $U$
or change a selector there without changing any amplitude
(\S\ref{sec:symmetry}). In particular the addresses in $U$ are distinct on
every configuration of nonzero amplitude.

\Needspace{6\baselineskip}
\begin{definition}[Accessibility]\label{def:accessible}
Fix such a component $U$ and one basis configuration $x$ with $\psi(x)\ne0$.
A qubit is accessible if the addresses of at least $3\ell/4$ of its shares
occur in $U$ in $x$. Count labels even when their addresses coincide.
A term is accessible if all its operands are.
\end{definition}

\begin{lemma}[Common witness]\label{lem:common}
In the main construction of \S\ref{sec:construction}, for every such $U,x$
there is a single nonzero vector $\varphi$ on the active register satisfying
$h_i\varphi=0$ for every accessible positive-arity term $i$, with the terms
reindexed on that register.\proofref{app:common}
\end{lemma}

For each accessible $r$, fix a mask $K_r$ of $3\ell/4$ available lanes.
Decode the corresponding bits of $x$ by a basis permutation $D_{K_r}$.
Write the result as $(z_r^*,e_r)$, where $e_r$ includes \emph{all} the other
decoded bits. For any logical string $z$, replace the same lanes by
$D_{K_r}^{-1}(z_r,e_r)$ and leave the rest of $x$ unchanged. The lists of
bits are disjoint, so this defines one configuration $B_x(z)$. Set
\begin{equation}\label{eq:section}
                \varphi(z)=\psi(B_x(z)).
\end{equation}
Inaccessible bits of $z$ are ignored. Restoring the original first bits
recovers $x$, so $\varphi$ is nonzero.

For a chosen term, gather its slots at one site and set the selector to
its index and the previously fixed masks. Call the resulting configuration
$x_i(z)$. Symmetry gives $\psi(x_i(z))=\varphi(z)$ for \emph{every} $z$.
Since $D_{K_r}$ permutes all basis strings, the site decoder cancels
$D_{K_r}^{-1}$ on every payload. Varying the operand bits leaves all other
decoded bits fixed, so the readout imposes~\eqref{eq:column}.

In Figure~\ref{fig:faces} this gives
$\psi(x_{AB}(010))=\psi(B_x(010))=\psi(x_{BC}(010))$.
The two tests may use different physical positions for the shares of $B$;
they must use the same $K_B$ and $e_B$.
\section{Construction of the swap sampler}\label{sec:construction}

There are two geometries. On the index graph each qubit sends its shares
to many addresses, to limit the effect of erasures. On the host graph a
permutation can bring many addressed slots to one site. The selector and
the local projector act only after those two geometries have been specified.

\subsection{The host and index graphs}\label{sec:host}

Let $a$ be the number of active qubits and $J$ the number of positive-arity
terms. A scalar identity forces positive input energy; in this case output
one identity check. Without such a term, discard scalar zeros but retain the
denominator $M$. If $J=0$, output one zero check. Otherwise relabel the
active qubits in increasing order and use the following parameters.

\begin{definition}[Slots and addresses]\label{def:host}
Given a positive walk length $p$, put
\[
   \ell=16^p,\quad d=4p+1,\quad b=\max(2,k\ell),\quad
   s=\ceil{\sqrt a},\quad N=s^2 .
\]
In the main case $N>4b$, set $t=\ceil{\sqrt{N/b}}$ and $V=t^2$.
The $V$ output sites are vertices of the \emph{host graph}. Each holds $b$
slots. A slot contains an address and $\ell$ lanes of $d$ bits each. Valid
addresses range from $0$ to $bV-1$. The first $N$ are the vertices of a
second graph, the \emph{index graph}. Its first $a$ vertices label the active
qubits. Sites, slots, addresses and lanes are numbered from zero.
\end{definition}

If $N\le4b$, put the active register and a uniform term selector at a single
site. Give weight $1/2$ each to the check of selector uniformity and to a
controlled input projector. Passing the first forces a product with the
uniform selector; passing the second then imposes every input kernel on the
other factor. This proves both the zero case and a violated-weight bound
of $1/2$ for positive input energy (\S\ref{app:exceptions}). We now assume $N>4b$.

Both graphs use the same eight affine moves on a square, with different
side lengths. On a square of side $m$, work modulo $m$. The four forward
moves, numbered $0,1,2,3$, are
\[
  (x+2y,y),\quad(x,y+2x),\quad(x+2y+1,y),\quad(x,y+2x+1)
\]
from $(x,y)$, and labels $4$ through $7$ give their respective inverses.
We retain loops and repeated edges. This is the Margulis graph as presented
by Hoory, Linial and Wigderson~\cite[Construction~8.1]{hlw}. A vertex $(x,y)$
has index $mx+y$. The host edges specify which sites can exchange slots.
The index graph determines how to scatter the shares.

There are two kinds of padding. Rounding $a$ to $N$ makes a square on which
the moves act by permutations. Rounding the number of sites to $V$ gives
$bV\ge N$ places for addresses. The extra addresses need no data, but they
must be subject to the same uniqueness test as the first $N$. Otherwise
they could fill arbitrarily many slots and displace the useful shares.

\subsection{One permutation per lane}\label{sec:lanes}

On the index graph add eight stay labels $8,\ldots,15$. Every word $w$ of
length $p$ over the resulting alphabet specifies a permutation $\pi_w$:
apply the indicated moves in order. We use \emph{all} the words, taking $w$
also to denote its integer value in base sixteen, most significant digit first,
including leading zeroes.

\begin{definition}[Lane assignment]\label{def:lanes}
Share $w$ of source $r$ belongs in lane $w$ at address $\pi_w(r)$.
Equivalently, lane $w$ at address $h<N$ has source $\pi_w^{-1}(h)$.
An honest configuration places zeros there if that source is a padding
index, and fills every address $h\ge N$ with zeros in all lanes.
\end{definition}

\begin{figure}[ht]
  \centering
  \begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
  \node[anchor=east] at (-.5,2.95) {source};
  \node[anchor=east] at (-.5,.9) {address};
  \node[anchor=east] at (-.5,.07) {lane $0$};
  \node[anchor=east] at (-.5,-.63) {lane $8$};
  \foreach \i/\x/\z in {0/1/0,1/5/4,2/9/8}{
    \node[ink] (s\i) at (\x,2.95) {$r_{\i}=(\z,2)$};
    \node[ink] (a\i) at (\x,.9) {$(\z,2)$};
    \draw[ink!50] (\x-1.42,.42) rectangle (\x+1.42,-.98);
    \draw[ink!50] (\x-1.42,-.28) -- (\x+1.42,-.28);
    \draw[->,ink!75,densely dashed] (s\i) -- (a\i);
    \node[ink] at (\x,-.63) {share $(r_{\i},8)$};
  }
  \foreach \i/\j/\x in {0/1/5,1/2/9,2/0/1}{
    \draw[->,leftface,thick,preaction={draw=white,line width=3pt}]
      (s\i.south) -- (a\j.north);
    \fill[leftface!8] (\x-1.4,-.26) rectangle (\x+1.4,.4);
    \node[leftface] at (\x,.07) {share $(r_{\i},0)$};
  }
\end{tikzpicture}\space\space
  \caption{Two labels on the index square of side 12, for $p=1$. At height
  $y=2$, lane $0$ (solid) adds four modulo 12 to the first coordinate;
  lane $8$ (dashed) stays still. The two lanes at $(4,2)$ have different
  owners. These depend on the address, not the physical slot number.
  Only three sources and two of the sixteen lanes are shown.}
  \label{fig:lanes}
\end{figure}

At a fixed lane label, the inverse permutation identifies the owner even
when the payload is arbitrary. Different lanes at one address can belong
to different sources. The union of the slots needed for a term on at most
$k$ sources has size at most $k\ell\le b$, so it fits at one site.

\subsection{Reversible erasure recovery}\label{sec:shares}

Interpolation recovers a classical bit. Coherent recovery must also erase
all information about that bit from the remaining registers. Otherwise
a local projector sees the wrong interference: on
$(\ket0\ket{e_0}+\ket1\ket{e_1})/\sqrt2$ with unit environment vectors,
the probability of $\ket+$ on the first register is
$(1+\operatorname{Re}\langle e_0,e_1\rangle)/2$.

\begin{definition}[Share encoding]\label{def:code}
Work over $F=\F_{2^d}$ with the binary representation of
\S\ref{app:field}. The masks $1,\ldots,\ell$ denote distinct nonzero field
elements $\xi_0,\ldots,\xi_{\ell-1}$, in that order. Write $m=\ell/2$. For a
basis bit $z\in\{0,1\}\subset F$ put
\[
 f_{z,c}(X)=z+\sum_{j=1}^{m-1} c_j X^j,\qquad
 \ket{\overline z}=|F|^{-(m-1)/2}
       \sum_{c\in F^{m-1}}\ \bigotimes_{w=0}^{\ell-1}\ket{f_{z,c}(\xi_w)} .
\]
Extend the encoding linearly. A mask $K$ specifies $3\ell/4$ retained lanes,
ordered by increasing label.
\end{definition}

The encoding adapts the quantum polynomial code of Cleve, Gottesman and
Lo~\cite[proof of Theorem~5]{cgl}.

\begin{lemma}[Recovery with a common environment]\label{lem:decode}
For every mask $K$ there is a permutation $D_K$ of the computational
basis strings of the retained data. It recovers $z$ in the first output bit
and satisfies
\[
 (D_K\otimes\id_{K^c})\ket{\overline z}=\ket z\ket{\eta_K}
 \qquad (z=0,1)
\]
with the same normalized state $\ket{\eta_K}$ on the remaining outputs
and omitted shares. Relabelling the physical wires while preserving their
list order just relabels the action of $D_K$.\proofref{app:decode}
\end{lemma}

The decoder changes coordinates from the values at $m$ retained points
to the value at zero and $m-1$ further evaluations. We deliberately include
\emph{every omitted point} among these further evaluations. We can then vary
the value at zero while keeping the omitted shares fixed. The excess retained
points supply residuals, which vanish on honest data. Keeping these residuals
makes the change of coordinates invertible everywhere.

\subsection{Local projectors}\label{sec:tests}

A site must be able to request any active term without a separate projector
for each possible request. Add a \emph{selector}: $\ceil{\log_2 J}$ bits for
the positive-arity term index, followed by $k$ masks of $\ell$ bits each.
The selector is stationary. Swaps and rotations move addresses and payloads
together, but leave the choice of test at the site.

\begin{definition}[Host ensemble]\label{def:checks}
At each vertex put the following twelve projector occurrences, each with
weight $1/(12V)$. Passing a check means belonging to its kernel. The matrix
formulas, including the convention for invalid requests, are in
\S\ref{app:checks}.
\smallskip
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{.98\linewidth}{@{}clY@{}}
\toprule
Number & Check & What passing requires \\
\midrule
1 & Rotation & Invariance under cyclic shifts of the site's slots.\\
8 & Edge swaps & For each labelled edge, invariance under exchange of
the first slots of its endpoints. A loop gives a zero projector.\\
1 & Addresses & Addresses at this site are distinct and in range on every
configuration with nonzero amplitude.\\
1 & Selector & Amplitudes are independent of this site's selector value
when everything else is fixed.\\
1 & Readout & For each valid request, decode the requested lanes and
impose the selected term on the first decoded bits.\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip
\end{definition}

An unavailable request contributes a zero readout block. This convention
lets the honest state pass at every placement. Conversely, symmetry lets
the soundness proof choose a placement where a particular request succeeds.
Selector uniformity then forces the kernel equation on that block.
\clearpage
\section{Completeness}\label{sec:complete}

When $u=0$, a ground vector is killed by every input projector: its energy
is a sum of nonnegative squared norms. Removing unused wires leaves a
nonzero common zero $\chi$ on the active register, by taking a nonzero
column in the unused coordinates. The exceptional outputs of
\S\ref{sec:host} preserve a common zero directly.

\begin{proposition}[Exact host completeness]\label{prop:honest}
If the active terms annihilate a common nonzero vector, then so do
the host checks.\proofref{app:honest}
\end{proposition}

Encode $\chi$ qubit by qubit using Definition~\ref{def:code} and distribute
the shares by Definition~\ref{def:lanes}. Start with one slot per address,
including the zero-filled padding. Superpose all bijections of these slots
to positions with equal amplitude, and tensor with a uniform superposition
of selector strings at every site. Different placements have distinct
address arrays, so the resulting vector is nonzero.

The address arrays have no repetitions. Rotations and swaps permute the
summands, and the selector checks fix the uniform factors. It remains to
check a readout. Fix a placement and a selector for which the request is
available. On a basis string $y$ of its operands, the tensor product of
the requested decoders acts as
\[
  \bigotimes_{r\in S_i}\ket{\overline{y_r}}
       \ \longmapsto\ \ket y\otimes\bigotimes_{r\in S_i}\ket{\eta_{K_r}},
\]
up to wire order, by Lemma~\ref{lem:decode}. The second factor is independent
of $y$. Thus projection on the first factor acts on exactly the operand
column of $\chi$, including its phases. Every such column lies in
$\ker\loc i$, and unavailable requests have zero reject operator.
All checks annihilate the same vector.

Completeness used a property of the code: the environment does not reveal
the recovered bit. In soundness the data can be arbitrary. The role of the
decoder there is only to provide invertible coordinates in which the
environment can be held fixed.
\section{Soundness}\label{sec:loss}

Let $\psi$ be an arbitrary unit output vector on the host. Write
$\eps=\wt(\psi)$ and assume $\eps<\capval$; above the cap the claimed
inequality is automatic. We first find enough symmetry to apply
Lemma~\ref{lem:common}, then count the terms that lemma leaves uncontrolled.

\subsection{Permutation symmetry on the intact component}\label{sec:symmetry}

Each failed occurrence marks at most two sites, so at most $24\eps V$
vertices are removed. Expansion bounds the number cut off from the
largest remaining component. The factor $792$ below is $33\cdot24$.

\begin{proposition}[Intact component]\label{prop:component}
There is a connected component $U$ of unmarked sites, with at least two
vertices, such that
\[
                        V-|U|\le792\,\eps V .
\]
Every permutation of the slots in $U$ preserves $\psi$. For any configuration
$x$ with $\psi(x)\ne0$, its addresses on these slots are distinct and in
$\{0,\ldots,bV-1\}$.\proofref{app:intact}
\end{proposition}

A swap concerns only the first slots at its two ends. To exchange any chosen
slots across the same edge, rotate each of them into first position, swap,
then rotate back. Along a path, intermediate slots can be returned to their
initial positions (Figure~\ref{fig:transport}). The same reasoning explains
why the local address test has a global consequence. Any proposed pair of
equal addresses in $U$ could be brought together at one site, contradicting
that test on a configuration of unchanged, nonzero amplitude.

\begin{figure}[ht]
  \centering
  \begin{tikzpicture}[font=\small,point/.style={circle,draw=leftface,fill=white,inner sep=2pt,
 minimum size=5.8mm},line cap=round]
  \begin{scope}[yshift=1mm]
    \fill[leftface!6,rounded corners=11pt] (-.75,-.22) rectangle (4.65,2.77);
    \node[anchor=north west,leftface] at (-.73,2.78) {$U$};
    \coordinate (u) at (.25,1.66);
    \coordinate (v) at (1.93,2.05);
    \coordinate (w) at (3.75,1.63);
    \coordinate (l) at (1.02,.52);
    \coordinate (r) at (3.04,.47);
    \coordinate (m) at (5.45,.82);
    \draw[ink!60] (u)--(l)--(v)--(r)--(w) (l)--(r);
    \draw[ink!45,dashed] (r)--(m)--(w);
    \draw[leftface,line width=1.35pt] (u)--(v)--(w);
    \foreach \i in {u,v,w} \node[point] at (\i) {$\i$};
    \foreach \i in {l,r} \fill[leftface] (\i) circle (1.8pt);
    \draw[rightface,line width=1pt] ($(m)+(-.1,-.1)$)--($(m)+(.1,.1)$)
       ($(m)+(-.1,.1)$)--($(m)+(.1,-.1)$);
    \node[below=4pt,rightface] at (m) {marked};
  \end{scope}
  \begin{scope}[shift={(7.75,2.86)},x=.95cm,y=.69cm]
    \foreach \x/\lab in {1/u,2/v,3/w} \node at (\x,0) {$\lab$};
    \draw[ink!40] (.55,-.48)--(3.45,-.48);
    \foreach \y/\lab in {1/start,2/$uv$,3/$vw$,4/$uv$}
      \node[anchor=east] at (.29,-\y) {\lab};
    \foreach \x/\y in {1/1,2/2,3/3,3/4}
       \node[draw=leftface,fill=leftface!7,minimum size=5mm] at (\x,-\y) {$X$};
    \foreach \x/\y in {3/1,3/2,2/3,1/4}
       \node[circle,draw=rightface,fill=rightface!6,inner sep=1pt,minimum size=5mm] at (\x,-\y) {$Z$};
    \foreach \x/\y in {2/1,1/2,1/3,2/4} \node at (\x,-\y) {$Y$};
  \end{scope}
\end{tikzpicture}\space\space
  \caption{Transport inside an intact component, schematically. Ignore the
  marked site. On the path $u,v,w$, the exchanges $uv,vw,uv$ transpose
  the two outer slots and restore the middle one. The table follows whole
  slots $X,Y,Z$, including their addresses. Each exchange preserves the
  amplitude of the configuration.}
  \label{fig:transport}
\end{figure}

\Needspace{10\baselineskip}
\subsection{From missing addresses to inaccessible qubits}\label{sec:variance}

Choose one $x$ with $\psi(x)\ne0$ and keep it fixed. Let $T$ be the set
of indices in $\{0,\ldots,N-1\}$ whose addresses are absent from $U$ in $x$.
The bound $bV\le4N$ and the address test give
\begin{equation}\label{eq:missing}
        \delta:=\frac{|T|}{N}\ \le\ 3168\,\eps\ \le\ \frac18 .
\end{equation}
This is the reason for the cap: $3168/25344=1/8$.
Indeed, the $b|U|$ distinct intact addresses leave at most $b(V-|U|)$
addresses missing, including any missing padding (\S\ref{app:intact}).

A qubit becomes inaccessible when more than a quarter of its labels are
lost. Bounding the average loss gives only $4\delta$ as an upper bound
on the fraction of such indices. Routing every lane by the identity would
indeed make all shares at a missing address disappear together. To gain
a factor that grows with $p$ we use the variance.

\begin{definition}[Loss at an index]\label{def:loss}
On all $N$ padded indices define
\[
        f_T(r)=\frac{1}{\ell}\sum_{w=0}^{\ell-1}\ind T(\pi_w(r)),
        \qquad I=\{r:f_T(r)>1/4\}.
\]
Thus $I$ contains exactly the inaccessible active qubits and any padding
indices that fail the same test.
\end{definition}

Every word is a permutation, so the mean of $f_T$ is $\delta$. Its variance
is smaller than that of the indicator of $T$, by a factor that decays
exponentially with the walk length.

\begin{proposition}[Sampling]\label{prop:sampling}
If $\delta\le1/8$, then
\[
    \frac{|I|}{N}\ \le\ 64\left(\frac{31}{32}\right)^{2p}\delta .
\]
\end{proposition}

Write $L$ for the lazy walk operator. Since all $16^p$ words are used,
$f_T=L^p\ind T$. On mean-zero functions $L$ has norm at most $31/32$
(\S\ref{app:sampling}). With uniform measure on the square,
\[
  \frac{|I|}{64N}\le\norm{f_T-\delta}_2^2
  \le(31/32)^{2p}\delta(1-\delta).
\]
The first inequality uses the distance $1/4-1/8$ from the threshold to
the largest permitted mean. This proves the sampling estimate for any
missing set $T$, including the one selected by the state (\S\ref{app:sampling}).

\subsection{Energy of the common witness}\label{sec:return}

Apply Lemma~\ref{lem:common} with this same $U,x$. Every term avoiding $I$
annihilates $\varphi$. Each of the remaining terms contributes at most one
after normalization, and a qubit occurs in at most $\Delta+1$ terms.

\begin{proposition}[Energy paid by inaccessible qubits]\label{prop:charge}
For this choice of $U,x$, we have $Mu\le(\Delta+1)|I|$.\proofref{app:charge}
\end{proposition}

Indeed, evaluate the Rayleigh quotient on $\varphi$ and sum over all terms
touching $I$. Since $a\le kM$ and $N\le4a$, division by the original term
count gives
\[
 u\le\frac{(\Delta+1)N}{M}\frac{|I|}N
 \le4k(\Delta+1)\cdot64(31/32)^{2p}\cdot3168\eps .
\]
Using $n$ instead of $a$ in the layout would lose control of $N/M$ on
inputs with many unused qubits.

\begin{proposition}[Gain before choosing the walk length]\label{prop:gain}
For the host with $p$ steps and $u>0$ the guaranteed violated weight is
\[
  \wt(\psi)\ \ge\
  \min\left\{\capval,\
      \frac{u\,(32/31)^{2p}}{811008\,\max(1,k)(\Delta+1)}\right\}.
\]
\end{proposition}

The only division by $\norm{\varphi}^2$ occurs in the Rayleigh quotient.
Every controlled term is exactly zero before that division, regardless of
the size of $\psi(x)$. This is the step that distinguishes a kernel
argument from a bound on energy.
\section{Complexity and limitations}\label{sec:cost}

\subsection{Walk length and local dimension}

A longer index walk improves the variance estimate but increases both
the number of slots and the number of lanes per slot. The schedule below
budgets for their product.

\begin{definition}[Schedule]\label{def:schedule}
Write $\bits(x)$ for the binary length of a nonnegative integer $x$, with
$\bits(0)=0$. With $h=\bits(n+2)$, take
\[
   p=\max\{1,\floor{(\log_2 h)/16}\},\qquad
   \ell=16^p,\qquad d=4p+1 .
\]
\end{definition}

Then $\ell\le\max(16,h^{1/4})$ and $p\ge(\log_2 h)/16-1$. In particular
$(32/31)^{2p}\ge(31/32)^2(\log n)^\alpha$. Proposition~\ref{prop:gain}
now gives Theorem~\ref{thm:main} on the host. The scalar and one-site
branches were settled in \S\ref{sec:host}.

\begin{proposition}[Resources]\label{prop:resources}
With this schedule all branches have at most $10n$ sites, term-overlap
degree at most $38$ and the log-dimension bound of Theorem~\ref{thm:main}.
The main branch has $12V$ occurrences of equal weight.\proofref{app:resources}
\end{proposition}

\subsection{Compact generation}

\begin{proposition}[Uniform generation]\label{prop:generator}
For fixed $k$, one clocked bit-RAM halts on all bit strings in polynomial
bit-work. On a valid input its output parses without a remainder and decodes
to the prescribed ensemble. Neither the energy density nor a witness is part
of the input.\proofref{app:generator}
\end{proposition}

Since $n$ is written in binary, enumerating all $n$ qubits can take
exponential time in the input length. The machine visits only active wire
identifiers. It specifies each readout block by a term, a reversible
interpolation rule and an arrangement of wires.

The walk table has $N\ell$ rows, independent of the number of field-symbol
assignments. Changing a projector while keeping the same geometry changes
a literal word, not the interpolation circuit. The promised validity of
the input allows literal copying without computing matrix entries.

\Needspace{16\baselineskip}
\subsection{The obstruction to spectral soundness}\label{sec:limit}

Small energy need not leave even one nontrivial exchange in whose exact
kernel the state lies. Errors in approximate swaps can accumulate along a
path. There is also an obstruction even if every swap is exact. With
$\sigma=\ceil{\log_2 J}+k\ell$ selector bits, one requested setting has
weight $2^{-\sigma}$ in a uniform selector. A readout can reject with
certainty on that setting and contribute only $2^{-\sigma}$ to its mean
rejection if the other settings pass. In~\eqref{eq:section}, normalization
of a rare slice can likewise magnify an error without bound.

More generally, write a normalized state as
$\sum_y\sqrt{p_y}\ket y\ket{\xi_y}$, with normalized conditional vectors
on positive-weight branches. For a block-diagonal reject projector the energy is
\[
  E=\sum_y p_y\norm{P_y\xi_y}^2,\qquad
  \norm{P_y\xi_y}^2\le E/p_y\quad(p_y>0).
\]
For $E=0$ every such branch works. For $E>0$ the displayed bound becomes
vacuous as soon as $p_y\le E$. In particular, proving that a readout exists
and proving that it occurs often enough are different tasks.

The companion paper on spectral soundness{%
  \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
  \footnote[1]{\href[page=5]{../spectral_soundness/paper.pdf}{%
    \emph{Locality-Preserving Quantum Gap Amplification with Spectral Soundness}}
    (2026), \S3.1.}} replaces the chosen slice by a
trace-preserving decoder. Its packet walk bounds the probability that a
local check sees exactly the shares used by that decoder. The gain there
is a fixed factor in energy; the growing factor proved here is in violated
weight.
\section{Open problems}

\subsubsection*{Local dimension and polylogarithmic gain}
Can two-local checks of bounded overlap achieve the same polylogarithmic
gain with polynomial local dimension? The present slot layout stores an
address alongside each payload. Compressing the addresses would have to
preserve both the local distinctness test and the ability to gather an
arbitrary accessible term.

\subsubsection*{Robust extraction}
Can a swap-based construction give a quantitative analogue of
Lemma~\ref{lem:common} without paying the inverse probability of a selector
setting? A useful statement would bound the energy of one normalized decoded
state by the average rejection of the physical checks, with a coefficient
that decreases as the index walk length increases.

\subsection*{Formalization and disclosure}
Theorem~\ref{thm:main} and Corollary~\ref{cor:violations} are formalized
in Lean~4, including the affine-square estimate and the polynomial
bit-work bound.\footnote{\url{https://github.com/leoveanv/formal_physics}}
The proofs use propositional extensionality, classical choice and quotient
soundness.

GPT 6.2 Astra assisted with the mathematical argument, Lean formalization,
writing, figures, correspondence tables and reference checks.
\clearpage
\appendix
\section{Geometry and sampling}\label{app:geometry}

\subsection{The opening example}\label{app:angle}
Choose phases and an orthonormal basis so that the two kernel lines are spanned
by $(1,0)$ and $(\cos\theta,\sin\theta)$. The average of the two rank-one
projectors onto their orthogonal complements has trace one and determinant
$\sin^2\theta/4$. Its smaller eigenvalue is
$(1-\cos\theta)/2=\sin^2(\theta/2)$. The unit vector on the bisector has
this expectation, since its squared distance to either line is
$\sin^2(\theta/2)$. For $\theta>0$ the two kernels intersect only at zero.
Taking a unit vector on either line violates exactly one check, so the minimum
violated weight is $1/2$. For $\theta=0$ it is zero.

\subsection{A uniform bound on the square}\label{app:fourier}

On $G=(\Z/m\Z)^2$, $m\ge1$, let $A$ denote the average of the eight
moves in \S\ref{sec:host}, acting on functions by precomposition. The inverse
of each move is on the list with the same multiplicity, so $A$ is self-adjoint.
We use counting measure and follow the weighted Fourier method
of~\cite[\S8]{hlw}.

\begin{lemma}[Affine square]\label{lem:fourier}
For real $f$ of sum zero on $G$,
\[
                 \langle f,Af\rangle\le\frac{15}{16}\norm f_2^2.
\]
\end{lemma}

\begin{proof}
Put $\omega=\exp(2\pi\mathrm i/m)$ and
$\widehat f(z)=\sum_{v\in G}\omega^{-z\cdot v}f(v)$.
Summing the two geometric series in
$\sum_z\omega^{z\cdot(u-v)}$ gives $m^2$ for $u=v$ and zero otherwise.
Thus $m^2\langle f,g\rangle=\sum_z\overline{\widehat f(z)}\widehat g(z)$.
For real $f$, a move and its inverse contribute equally to the quadratic
form. It suffices to add the four forward correlations and divide by four.

Write $X_j(u,v)=(u+2v+j,v)$ and $Y_j(u,v)=(u,v+2u+j)$ for $j=0,1$.
Changing variables in the horizontal pair gives
\[
  \widehat{f\circ X_j}(x,y)=\omega^{jx}\widehat f(x,y-2x)
  \qquad (j=0,1).
\]
For the vertical pair interchange the roles of the coordinates. The two
terms of a pair travel along the same edge of the frequency graph. Their
phases add before we take absolute values.

For a residue $x$ let $r(x)$ be its distance from zero modulo $m$, and put
$c(x)=\cos(\pi r(x)/m)$. Then $c(x)\ge0$ and $|1+\omega^x|=2c(x)$.
For a frequency edge joining radii $a,b$ of the changing coordinate, use
\[
 B(a,b)=
 \begin{cases}
 4/5 & a<b,\\
 1 & a=b,\\
 5/4 & a>b .
 \end{cases}
 \qquad
 2uv\le B(a,b)u^2+B(b,a)v^2 .
\]
The inequality follows by completing a square since the weights are reciprocal.
The smaller radius pays less when an edge goes outwards. Put
\[
 W(x,y)=B(r(x),r(x-2y))+B(r(x),r(x+2y)).
\]

For the horizontal pair write $u_{x,y}=|\widehat f(x,y)|$. Taking real
parts and bounding by moduli gives
\begin{align*}
 m^2\langle f,f\circ X_0+f\circ X_1\rangle
 &=\Re\sum_{x,y}\overline{\widehat f(x,y)}
        (1+\omega^x)\widehat f(x,y-2x)\\
 &\le\sum_{x,y} 2c(x)u_{x,y}u_{x,y-2x}\\
 &\le\sum_{x,y} c(x)W(y,x)u_{x,y}^2 .
\end{align*}
For the last line use the weighted inequality with radii $r(y)$ and
$r(y-2x)$. The first square contributes $B(r(y),r(y-2x))$. Reindexing
$y-2x$ as $y$ in the second square leaves $c(x)$ unchanged and gives
$B(r(y),r(y+2x))$. Adding the vertical pair gives
\begin{equation}\label{eq:fourier}
  4m^2\langle f,Af\rangle
  \le \sum_{x,y} |\widehat f(x,y)|^2
       \bigl(c(x)W(y,x)+c(y)W(x,y)\bigr).
\end{equation}

We bound the parenthesis by $73/20$ away from $(0,0)$. Write $a=r(x)$,
$b=r(y)$. Changing either sign does not change $W$, so we may compute
with the nonnegative representatives $a,b$.

\emph{Inside the diamond $2(a+b)<m$.}
If $b>0$, then both $a+2b$ and $m-a-2b$ exceed $a$; the plus neighbor is
strictly farther out, even when the representative crosses $m/2$.
If $a<b$, both $2b-a$ and $m-2b+a$ exceed $a$, so the minus neighbor
also goes outwards. If $a=b>0$, the minus neighbor has the same radius.
When $a>b$ we bound the minus weight by $5/4$. Finally if $b=0$ then
$a>0$ and the sum of the two weights is $2$. Consequently
\[
 W(x,y)\le
 \begin{cases}
  8/5 & a<b,\\
  9/5 & a=b,\\
  41/20 & a>b .
 \end{cases}
\]
Adding the bound with $a,b$ interchanged gives at most $73/20$, and the
cosines can only decrease this sum.

\emph{Outside, including the boundary.}
The two angles are in $[0,\pi/2]$ and sum to at least $\pi/2$.
Hence $c(x)+c(y)\le\cos(\pi a/m)+\sin(\pi a/m)\le\sqrt2\le17/12$.
Since each $W$ is at most $5/2$, the parenthesis is at most
$85/24\le73/20$.

The zero coefficient vanishes. By Parseval, \eqref{eq:fourier} gives the
bound $73/80\le15/16$. For $m=1$ the only mean-zero function is zero.
\end{proof}

\subsection{What survives vertex deletion}\label{app:deletion}

\begin{lemma}[Deletion]\label{lem:deletion}
On the host square let $B$ be a set of at most $24\eps V$ marked vertices,
with $0\le\eps\le1/25344$. After deleting $B$ there is a component $U$
larger than $V/2$, with $V-|U|\le792\eps V$.
\end{lemma}

\begin{proof}
For $S$ of size at most $V/2$, apply Lemma~\ref{lem:fourier} to
$\ind S-|S|/V$. Since constants are fixed by $A$, the number of labelled
arcs leaving $S$ is
\[
 8\langle \ind S,(\id-A)\ind S\rangle
 \ \ge\ \frac{8}{16}|S|(1-|S|/V)\ \ge\ |S|/4 .
\]
A loop never crosses a cut. Apply the estimate to each remaining component
of size at most $V/2$. Its outgoing arcs all enter $B$. Each vertex has
eight incoming arcs, so these components together have at most $32|B|$
vertices. Including $B$ accounts for at most $33|B|\le792\eps V<V$.
Every vertex not yet counted lies in a component larger than $V/2$, and
there can be only one such component.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:sampling}}\label{app:sampling}

On the index square use the uniform probability measure. The operator
$A$ has norm at most one by the triangle inequality for its eight
permutations. The lazy operator $D=(\id+A)/2$ is therefore positive
semidefinite. By Lemma~\ref{lem:fourier} its restriction to mean-zero
functions has spectrum in $[0,31/32]$. Here the upper Rayleigh bound is
enough precisely because of the stay labels.

Averaging over the first letter of a word and then over its suffix gives
$f_T=D^p\ind T$, by induction starting with the empty word. The averaging
preserves the mean $\delta$. Thus
\[
 \var(f_T)=\norm{D^p(\ind T-\delta)}_2^2
       \le (31/32)^{2p}\delta(1-\delta).
\]
Each index in $I$ has $f_T(r)>1/4$, so
$|f_T(r)-\delta|\ge1/8$ when $\delta\le1/8$. Summing the squared
deviations over these indices alone gives
$|I|/(64N)\le\var(f_T)$.\qed
\section{Polynomial shares and reversible recovery}\label{app:shares}

\subsection{The field and its binary representation}\label{app:field}

Let $\ell=16^p$, $d=4p+1$ and $m=\ell/2$. A mask $j$ denotes the
polynomial over $\F_2$ with coefficient of $X^i$ equal to bit $i$ of $j$,
starting at the least significant bit. Among the masks in
$[2^d,2^{d+1})$, take the first whose polynomial has no divisor with
mask in $[2,2^{\floor{d/2}+1})$. This is precisely the test for an
irreducible monic polynomial of degree $d$: a proper factorization has
a factor of positive degree at most $d/2$.

For existence, in a splitting field the roots of $X^{2^d}-X$ are distinct
(the derivative is $-1$), and form a field since the $2^d$-power map
respects addition and multiplication. The Frobenius orbits on these
roots have lengths dividing $d$. Those of proper length contain altogether
at most $\sum_{j=1}^{\floor{d/2}}2^j<2^d$ elements, since a root with
orbit length $j$ solves $X^{2^j}=X$. An orbit of length $d$ gives an
irreducible polynomial: the product of its linear factors has coefficients
fixed by Frobenius, hence in $\F_2$, and every binary polynomial vanishing
at one orbit member vanishes at all. The search thus succeeds.

Reduce modulo the chosen polynomial to obtain $F$. Its $2^d=2\ell$
elements have unique masks of $d$ bits. Addition is bitwise exclusive-or.
For multiplication add the shifts of one mask selected by the bits of
the other and cancel leading terms with shifted copies of the modulus,
in descending degree. Each cancellation preserves the residue and removes
the current highest term. The resulting mask is the unique remainder.
Nonzero $v$ has inverse $v^{2^d-2}$ by the order of the multiplicative
group. In particular the masks $1,\ldots,\ell$ in Definition~\ref{def:code}
are distinct nonzero field elements, not the successive sums of $1$ in
a field of characteristic two.

\subsection{Coordinates of the decoder}\label{app:decoder}

For an ordered list $S$ of $m$ distinct points and any list $R$ of
points, let $E_{S\to R}$ take the values of a polynomial of degree less
than $m$ on $S$ to its values on $R$. In coordinates,
\[
 (E_{S\to R}v)_y
  =\sum_{x\in S}v_x\prod_{\substack{x'\in S\\x'\ne x}}
                   \frac{y-x'}{x-x'}\qquad (y\in R).
\]
The denominators are nonzero. The displayed polynomial takes the specified
values on $S$, and uniqueness follows from the root bound. When $R$ also
has $m$ distinct points the map is invertible, with inverse $E_{R\to S}$.

\newpage
\begin{definition}[Reversible decoder]\label{def:decoder}
List the nodes of $K$ in label order. Split them into the first $m$ nodes
$P$ and the remaining $\ell/4$ nodes $R$. Concatenate the omitted nodes
and the retained nodes, each in label order. Form $Y$ by prepending zero
to the first $m-1$ entries of this concatenation. For retained values $(v_P,v_R)$
set
\begin{equation}\label{eq:decoder}
 D_K(v_P,v_R)=
 \bigl(E_{P\to Y}v_P,\ v_R+E_{P\to R}v_P\bigr).
\end{equation}
The first bit is the low bit of the first symbol. Wire order is lane first,
then increasing bit number within that lane.
\end{definition}

The list $Y$ has $m$ distinct elements. It contains every omitted node,
since $\ell/4\le m-1$. The inverse of~\eqref{eq:decoder} first reconstructs
$v_P$ from the first block by $E_{Y\to P}$, then adds $E_{P\to R}v_P$
to the residual block again. This verifies invertibility on arbitrary data.

To implement this permutation, use the wires of $P$ as pivots. In the
chosen basis, interpolation is a binary linear map. Its column at wire $i$ is obtained
by applying the formula to the unit mask $2^i$, packing the field elements
in successive $d$-bit groups. For each one-entry of the matrix
$E_{P\to R}$, XOR the corresponding pivot bit into the corresponding
residual bit. The controls are unchanged, so these gates perform exactly
the second update in~\eqref{eq:decoder}. On the pivot bits reduce the
binary matrix of $E_{Y\to P}$ to the identity by row swaps and row
additions. At column $i$, the first $i$ columns have already been reduced;
invertibility gives a pivot in a remaining row. Swapping it into place and
clearing the column preserves the earlier columns. The product of these
row operations is the inverse matrix $E_{P\to Y}$. Performing the
operations on the bit vector therefore gives the first update.

Every gate uses only the ordered list of chosen wires. Relabelling the
wires conjugates each gate by the same relabelling and thus conjugates
their composition. No bit outside that list changes, and the output on
the list depends only on the input there. In particular two decoders on
disjoint lists commute, even when their wires occupy the same slot.

\subsection{Proof of Lemma~\ref{lem:decode}}\label{app:decode}

Different pairs $(z,c)$ in Definition~\ref{def:code} give distinct full
evaluation strings by polynomial uniqueness. This proves normalization
and orthogonality of the two codewords. On one such string, the second
block of~\eqref{eq:decoder} vanishes and the first consists of $z$ followed
by the $m-1$ values on $Y\setminus\{0\}$, in target order. Call the latter
list $e$. For fixed $z$ the map $c\mapsto e$ is bijective: prescribing
$z$ and $e$ specifies a unique polynomial of degree less than $m$.
The omitted shares are coordinates of $e$; denote this projection by
$\rho_K(e)$.

The field symbol $z$ is encoded as the bit $z$ followed by $d-1$ zero
bits. With a fixed reordering of the other wires the environment is
therefore
\[
 \ket{\eta_K}
  =|F|^{-(m-1)/2}\sum_{e\in F^{m-1}}
     \ket{0^{d-1}}\ket e\ket{0^{d\ell/4}}\ket{\rho_K(e)} .
\]
This expression has no dependence on $z$, including in its phases.
Linearity gives the same factorization with an arbitrary reference
register entangled with the encoded bit. The wire assertion follows from
the gate description above.\qed

\subsubsection*{A useful consequence}
For a fixed mask one can change the constant term from $z$ to $z'$
without changing any omitted share or any decoded bit except the first.
Keep $e$ fixed and interpolate on $Y$ again. This operation is bijective,
with inverse given by restoring $z$. Each local readout uses the
bijection for its chosen mask.
\section{The local checks}\label{app:checks}

Throughout Appendices~\ref{app:checks}--\ref{app:soundness} we are in the
main case of Definition~\ref{def:host}, except when assembling the theorem.
Remove zero scalars and reindex the active qubits in increasing order.
Write $h_i$ for the extensions to the active register, $\loc i$ for the
local matrices, and $S_i$ for their ordered operand lists. The $J$ remaining
occurrences keep their relative order, including repetitions. The sum on this
register is $\Hact$; its relation to $\Hin$ is proved in \S\ref{app:exceptions}.

\subsection{Basis and controls}\label{app:basis}

Let $[r]=\{0,\ldots,r-1\}$. A slot position is a pair in $[V]\times[b]$.
For a configuration $x$ write $h_x(v,j)$ for its address at $(v,j)$ and
$y_x(v,j,w)$ for the $d$-bit symbol in lane $w$. Set
\[
  \beta=\ceil{\log_2(bV)},\quad \iota=\ceil{\log_2 J},\quad
  \sigma=\iota+k\ell .
\]
The computational basis at a site consists of $b$ slots of $\beta+d\ell$
bits each and one selector of $\sigma$ bits. All bit strings, including
addresses outside $[bV]$, occur in the basis. In a slot the address occupies
the low bits. The lanes follow in label order. The selector has the term
index in its low $\iota$ bits and then $k$ blocks of $\ell$ bits; a one
means retain the corresponding lane. For $J=1$ the term index is always
zero. These registers give
\begin{equation}\label{eq:dimension}
                    q=2^{\sigma+b(\beta+d\ell)} .
\end{equation}

The following elementary observation applies to arbitrary ordered ports.
It will be used twice, once in each direction of the reduction.

\begin{lemma}[Columns]\label{lem:column}
Let $P$ act on a list $S$ of distinct tensor factors. Its extension by identity
annihilates a vector $\phi$ precisely when for every fixed choice of the
other basis coordinates the column $(\phi(z[S\gets y]))_y$ belongs to
$\ker P$. If the operation is controlled by some of the other coordinates,
use the corresponding block of $P$ for each such column.
\end{lemma}

\begin{proof}
Order the factors as the list $S$ followed by its complement. For each
complement string $c$ the output coordinate at $(u,c)$ is
$\sum_y P_{u,y}\phi(y,c)$. Requiring every such coordinate to be zero
gives the equivalence. A direct sum over controls merely changes which
matrix is used at the fixed $c$.
\end{proof}

\subsection{Matrices and kernel conditions}\label{app:blocks}

A permutation $D$ of basis strings acts by $\ket y\mapsto\ket{D(y)}$;
thus the amplitude function after applying it is $\psi\circ D^{-1}$.
We use the same letter for a permutation and its unitary. Each check
below is tensored with identity outside its stated support.

\subsubsection*{Rotation}
Let $R_v$ rotate the slots at vertex $v$ by one, leaving its selector
alone. The projector is
\[
          \id-\frac1b\sum_{j=0}^{b-1}R_v^j .
\]
The average is self-adjoint by pairing inverse powers, and idempotent
since every power occurs $b$ times in its square before normalization.
Its image is the invariant subspace: left multiplication by $R_v$ fixes
the average, and the average fixes every invariant vector. The check
therefore vanishes exactly on rotation-invariant vectors.

\subsubsection*{Swaps}
For each of the eight labels at $v$ let $v'$ be the endpoint. If $v'\ne v$,
write $S_{vv'}$ for the exchange of slots $(v,0),(v',0)$, including their
addresses. Use $(\id-S_{vv'})/2$. This is an orthogonal projector because
the exchange is a self-adjoint involution; its kernel consists of invariant
vectors. If $v'=v$ use the zero projector on $v$. Both directions of a
non-loop edge are counted, as are parallel labels.

\subsubsection*{Address validity}
Use the diagonal projector with entry one if any address at $v$ is at
least $bV$ or two addresses there coincide, and zero otherwise. Its kernel
is supported on configurations satisfying the local address rules.

\subsubsection*{Selector}
Let $\ket{+_\sigma}=2^{-\sigma/2}\sum_{s'\in[2^\sigma]}\ket{s'}$.
Use $\id-\ket{+_\sigma}\bra{+_\sigma}$ on the selector alone. By
Lemma~\ref{lem:column}, passing is equivalent to equality of amplitudes
for all settings of this selector with the rest of the configuration
fixed. This includes settings which will not make a valid readout.

\subsubsection*{Readout}
The controls are the address tuple at $v$ and its selector. The matrix is
a direct sum over these controls. The following rule specifies every
block, including those outside the support of an honest state.

\begin{definition}[Readout block]\label{def:block}
If the term index is not in $[J]$, use zero. Otherwise let $i$ be the
selected occurrence, of arity $h$ with ordered operands $r_1,\ldots,r_h$.
Only the first $h$ masks matter. Require each to have size $3\ell/4$.
For every $w$ in the $j$th mask find the unique slot at $v$ whose address
is $\pi_w(r_j)$. Use zero if a size is wrong, a lookup fails or is ambiguous,
or two first output wires coincide. Otherwise apply the respective decoders
in operand order to the fetched lane lists. Write $D$ for their product
on the site payload, and $F_i$ for the ordered list of first output wires.
The block is
\begin{equation}\label{eq:block}
                   D^*\,(\loc i)_{F_i}\,D ,
\end{equation}
where the middle factor is extended by identity on all other payload wires.
\end{definition}

The unique lookup can equivalently test addresses $h'<N$ by
$\pi_w^{-1}(h')=r_j$. A pair consisting of a slot and a lane cannot be
selected for distinct operands: the inverse has only one value. Within
an operand no label repeats. Thus all wire lists in a successful lookup
are disjoint. The product $D$ is a permutation on all bit strings, not
just the code subspace. Even on invalid address tuples, each block is
either zero or the unitary conjugate of an orthogonal projector.
The address projector enforces validity independently of the readout.

Fix everything outside the site payload, including the controls, and
write $v_0(y)$ for the resulting amplitude at payload $y$. In a successful
block, passing is equivalent to
\begin{equation}\label{eq:readkernel}
             (\loc i)_{F_i}\,(v_0\circ D^{-1})=0 .
\end{equation}
Indeed, multiply the block equation on the left by $D$. Applying
Lemma~\ref{lem:column} now fixes the remaining decoded payload wires
and varies only $F_i$. This establishes the promised kernel conditions.

\subsubsection*{Weights and degree}
There are exactly $V(1+8+1+1+1)=12V$ occurrences, including zero
projectors. Hence the stated weights sum to one. Each vertex occurs
in its twelve anchored checks and in at most eight more, since each
edge label is a permutation. A check on one or two vertices therefore
overlaps at most $2(20-1)=38$ other occurrences. The subtraction is
made at each endpoint because the check itself is in both incidence lists.
\section{Proof of Proposition~\ref{prop:honest}: exact completeness}\label{app:honest}

Let $\chi\ne0$ be a vector on the active register with $h_i\chi=0$ for
all $J$ terms. We construct a host vector and verify the readout
equation with the environment fixed.

\subsubsection*{The honest vector}
Choose a bijection $e:[V]\times[b]\to[bV]$ from slot positions to
addresses, a selector value at each site, a logical string $z\in\{0,1\}^a$
and an independent coefficient list $c_r\in F^{m-1}$ for every active
qubit $r$, where $m=\ell/2$. At address $h<N$, lane $w$ has value
\[
  \begin{cases}
    f_{z_r,c_r}(\xi_w) & \text{if }r=\pi_w^{-1}(h)<a,\\
    0 & \text{otherwise}.
  \end{cases}
\]
All lanes at $h\ge N$ are zero. Assign this configuration amplitude
$\chi(z)$, and assign zero to configurations not of this form. Denote the
vector by $\Psi$.

This prescription is unambiguous. Addresses and selectors determine
their own choices. For each source $r$, one can read the entire list of
$\ell$ evaluations by following its prescribed lane at every label. These
determine its polynomial of degree less than $m$, hence $z_r$ and $c_r$.
Thus distinct choices produce distinct configurations. In particular
$\Psi\ne0$.

Permuting slots acts only on the address bijection and the positions of
the corresponding payloads. Permuting the possible values of one selector acts only
on that selector. Both operations preserve the logical string and map
the set of honest configurations bijectively to itself. They also preserve its
complement. The rotation, swap and selector checks thus annihilate $\Psi$.
The address check does as well, since $e$ is a bijection.

\subsubsection*{Readout}
Fix a site and a successful control block as in Definition~\ref{def:block}.
Hold the rest of the configuration and every decoded payload bit off $F_i$
fixed. We must show that the column in~\eqref{eq:readkernel}, as the
decoded bits on $F_i$ vary, is killed by $\loc i$. An identically zero
column needs no further work. Otherwise choose a nonzero entry and recover
the honest configuration representing it, with logical string $z$.

For any replacement $y$ of the $h$ operand bits let $z'=z[S_i\gets y]$.
In each operand polynomial replace the constant term by the new bit and
refit the other coefficients as in \S\ref{app:decode}, using that operand's
mask. Leave every other polynomial fixed. The omitted shares stay unchanged;
all retained shares of each operand are at the chosen site. Distinct operands
use disjoint lanes, even if some of those lanes share a slot. The new
configuration therefore has the same addresses, selectors and exterior.
After decoding it agrees on every wire off $F_i$ and has $y$ on $F_i$.

Since $D$ is invertible, this is precisely the configuration used to
evaluate the column at $y$. Its amplitude is $\chi(z')$, including when
this number is zero. The full column is therefore
$(\chi(z[S_i\gets y]))_y$, which is killed by $\loc i$ by
Lemma~\ref{lem:column}. This proves~\eqref{eq:readkernel} for every
successful block. The other blocks are zero. Thus every check annihilates
the nonzero vector $\Psi$.\qed
\section{A witness shared by all accessible tests}\label{app:extraction}

\subsection{Proof of Proposition~\ref{prop:component} and the address bound}\label{app:intact}

Each failed occurrence has weight $1/(12V)$ and marks at most two sites.
The marked set therefore has size at most $24\eps V$. By
Lemma~\ref{lem:deletion} the largest remaining component $U$ has
$V-|U|\le792\eps V$ and $|U|>V/2$. The main case $N>4b$ gives
$t\ge3$, so $U$ has at least two vertices.

The symmetry argument applies to every unmarked component $U$ with
at least two vertices.
Conjugating an edge swap by powers of the two endpoint rotations gives a
transposition of any chosen pair of slots on adjacent distinct vertices.
The graph on slots with these transpositions as edges is connected.
Indeed a site path lifts to a slot path by choosing a slot at each intermediate
site. Two slots on the same site are connected through any neighboring site
in $U$, which exists by connectedness and size. Along a simple path
$v_0,\ldots,v_j$ in this slot graph, exchange consecutive pairs in order,
then in reverse order omitting the last pair on the return trip. The net
effect exchanges $v_0$ and $v_j$ and restores the interior. Transpositions
generate every permutation. All generators fix $\psi$ by
\S\ref{app:blocks}, so the same is true of every permutation of the intact
slots extended by identity elsewhere.

Fix $x$ with $\psi(x)\ne0$. All its intact addresses are in range. If two
coincided, some permutation would place the pair in one site, as $b\ge2$.
The resulting configuration has the same nonzero amplitude, contradicting
the address check at that site. This proves Proposition~\ref{prop:component}.

\Needspace{8\baselineskip}
Return to the largest component $U$ chosen above. It contains $b|U|$
distinct addresses out of $bV$, so at most $b(V-|U|)$ of the first $N$
are missing. Since
$t=\ceil{\sqrt{N/b}}$ and $\sqrt{N/b}>2$, we have $N\le bV\le4N$.
Consequently
\[
 \frac{|T|}{N}\le \frac{b(V-|U|)}N
             \le4\cdot792\,\eps\le1/8
\]
when $\eps\le1/25344$. This is~\eqref{eq:missing}.\qed

\subsection{Proof of Lemma~\ref{lem:common}}\label{app:common}

Fix any component $U$ as in the lemma. We construct the map $B_x$
in~\eqref{eq:section} and identify the columns read by each accessible term.

\subsubsection*{A fixed choice of wires}
For each accessible $r$, choose $K_r$ of size $3\ell/4$ among the
available labels. For $w\in K_r$ let $j(r,w)$ be the unique intact slot
position with address $\pi_w(r)$ in $x$. Its existence is the meaning
of availability; its uniqueness follows from \S\ref{app:intact}. If
$(j(r,w),w)=(j(r',w'),w')$, then $w=w'$ and applying $\pi_w^{-1}$
to the address gives $r=r'$. The lists $L_r$ of physical bits in these
lanes, ordered first by label and then by bit, are thus disjoint.

Write the decoded value of the bits of $x$ on $L_r$ as
\[
                D_{K_r}(x|_{L_r})=(z_r^*,e_r).
\]
Here $e_r$ denotes \emph{every} other bit, including any nonzero residuals
on malformed data. Define $B_x(z)$ to equal $x$ off these lists, with
\[
        B_x(z)|_{L_r}=D_{K_r}^{-1}(z_r,e_r)
                \qquad(r\text{ accessible}).
\]
The lists may span several sites; the next permutation gathers the
operands of one term. Inaccessible coordinates have no lists.
Extending $z^*$ arbitrarily on those coordinates
gives $B_x(z^*)=x$. Thus the vector $\varphi(z)=\psi(B_x(z))$
satisfies $\varphi(z^*)\ne0$.

\subsubsection*{A placement for one term}
Fix an accessible occurrence $i$. The union of the slots in the lists of
its operands has size at most $|S_i|\ell\le b$. Choose a site $v\in U$,
inject the union into its $b$ slots, and extend the injection to a
permutation of the intact positions by bijecting the two complements.
Apply this permutation to $B_x(z)$ and set the selector at $v$ to $i$
and the masks $K_r$ for the operands in tuple order. Unused masks may
be zero. Call the resulting configuration $x_i(z)$. The index fits in
$\iota$ bits, including the case $J=1$.

All addresses are constant as $z$ varies. Each required lane is present
at $v$ after the permutation, with no second slot of the same address.
Thus the block succeeds and uses exactly the images of the lists $L_r$.
The chosen permutation and selector depend on $i$ but not on $z$.
By slot symmetry and selector invariance,
\begin{equation}\label{eq:stage}
                    \psi(x_i(z))=\varphi(z)
                    \quad\text{for all }z .
\end{equation}

\subsubsection*{The column identity}
Let $Y(z)$ be the payload at $v$ in $x_i(z)$ and let $D$ be its block
decoder. For $z'=z[S_i\gets y]$ we have
\begin{align}
 x_i(z')&=x_i(z)\quad\text{off the payload at }v,\notag\\
 D(Y(z'))&=D(Y(z))[F_i\gets y].\label{eq:replace}
\end{align}
For the first equality, every wire whose value can change belongs to
one of the operand lists, all of which were moved to $v$. For the second,
on each moved list the decoder acts as the original $D_{K_r}$ in the
relabeled coordinates, by Lemma~\ref{lem:decode}. Its output is $(y_j,e_r)$
for operand $j$ in place of $(z_r,e_r)$. No other list can change these
wires. Every wire off the union of lists is fixed by the decoder and has
the same input in both configurations.

\Needspace{10\baselineskip}
Now use $v_0$ of~\eqref{eq:readkernel} with the controls and exterior
of $x_i(z)$. For every $y$, equations~\eqref{eq:replace} and~\eqref{eq:stage}
give
\[
  (v_0\circ D^{-1})\bigl(D(Y(z))[F_i\gets y]\bigr)
   =\psi\bigl(x_i(z[S_i\gets y])\bigr)
   =\varphi(z[S_i\gets y]).
\]
The left side, as a column in $y$, is killed by $\loc i$ since $v$ passes
the readout. The right side is the column in~\eqref{eq:column}. This holds
for every $z$, so $h_i\varphi=0$ by Lemma~\ref{lem:column}. Since the
definition of $\varphi$ preceded the choice of $i$, the conclusion holds
simultaneously for all accessible occurrences.\qed
\section{Counting the loss and assembling the theorem}\label{app:soundness}

\subsection{Proof of Proposition~\ref{prop:charge}}\label{app:charge}

Apply Lemma~\ref{lem:common} on the component provided by
Proposition~\ref{prop:component}, with the same $x$ used to define $T$.
Let $E$ be the set of positive-arity occurrences whose reindexed projectors
do not annihilate the resulting vector $\varphi$. Every member of $E$
contains an active qubit in $I$, by the lemma and the definition of $I$.

If a qubit occurs at all, choose one occurrence containing it. Every other
occurrence containing that qubit overlaps the chosen one. Thus there are
at most $\Delta+1$ occurrences at any one qubit. Taking a union over the
active members of $I$ gives $|E|\le(\Delta+1)|I|$, even when a term
contains several inaccessible qubits.

For an orthogonal projector $P$ we have
$\langle\varphi,P\varphi\rangle=\norm{P\varphi}^2\le\norm\varphi^2$.
Using the equality of raw energies in \S\ref{app:exceptions} and the
variational principle, we obtain
\[
  Mu=\lambda_{\min}(\Hact)
     \le\frac{\langle\varphi,\Hact\varphi\rangle}{\norm\varphi^2}
     =\sum_{i\in E}\frac{\norm{h_i\varphi}^2}{\norm\varphi^2}
     \le |E|\le(\Delta+1)|I| .\quad\text{\qedsymbol}
\]

\subsection{Proof of Proposition~\ref{prop:gain}}\label{app:gain}

If $\eps\ge\capval$ there is nothing to prove. Otherwise the state is
nonzero, so some $x$ has nonzero amplitude. For this $x$ we can combine
Proposition~\ref{prop:charge}, Proposition~\ref{prop:sampling} and
\eqref{eq:missing}:
\[
  Mu\le (\Delta+1)\,N\cdot64(31/32)^{2p}\cdot3168\eps .
\]
The input has $a\le kJ\le kM$ active qubits, by counting ports. For
$a\ge1$, $\ceil{\sqrt a}\le2\sqrt a$, hence $N\le4kM$.
Use $4\cdot64\cdot3168=811008$, divide by $M>0$ and rearrange.
Replacing $k$ by $\max(1,k)$ only weakens the resulting estimate.
The violation counted in this argument is exactly $\wt(\psi)$ since
all $12V$ occurrences have weight $1/(12V)$.\qed

\subsection{Proof of Theorem~\ref{thm:main}}\label{app:assembly}

Choose the schedule of Definition~\ref{def:schedule} and the machine of
Proposition~\ref{prop:generator}. Appendix~\ref{app:generation} proves its
correctness and the resource bounds without any assumption on $u$.
The branch decision depends only on input data and this schedule.

For $u=0$ a scalar identity cannot occur. The all-zero and small cases
give zero output energy by \S\ref{app:exceptions}. In the main case,
$\lambda_{\min}(\Hact)=0$. A corresponding unit eigenvector is annihilated
by every active term, since its energy is a sum of squared norms.
Proposition~\ref{prop:honest} supplies a common nonzero vector for the
output checks. Their weighted sum is positive semidefinite and has this
vector in its kernel. Thus its least eigenvalue is zero.

For $u>0$ the all-zero case is impossible. The other exceptional outputs
have violated weight at least $1/2$ on every unit state, more than the cap.
For the main case write $h=\bits(n+2)$ and $R=32/31$. Since
$h\ge\log n$ and $p\ge(\log_2 h)/16-1$,
\[
 R^{2p}\ \ge\ R^{-2}h^{\log R/(8\log 2)}
          \ \ge\ (31/32)^2(\log n)^\alpha .
\]
Substitution in Proposition~\ref{prop:gain} gives exactly the claimed
$g$ and $\capval$. The same output works for every value of the energy
parameter.\qed

\subsection{Proof of Corollary~\ref{cor:violations}}\label{app:violations}

It suffices to consider $\nu_{\rm in}>0$ and $\wt(\psi)<\capval$.
The input then has no common zero. In the exceptional cases of
\S\ref{app:exceptions} every unit output vector would therefore violate
weight at least $1/2$, so we are on the host branch.

Normalize the witness $\varphi$ of \S\ref{app:charge}, tensor it with
any unit vector on the unused qubits and restore the original wire order.
The resulting unit vector $\xi$ violates exactly the occurrences in $E$:
the unused wires carry identities and all scalar terms are zero. Hence
\[
  M\nu_{\rm in}\le\bigl|\{i:h_i\xi\ne0\}\bigr|=|E|\le(\Delta+1)|I|.
\]
Starting with this count in place of the energy bound in \S\ref{app:gain}
and applying the same schedule as in \S\ref{app:assembly} gives the
claimed constants.\qed
\section{Resources and a uniform bit algorithm}\label{app:generation}

\subsection{Removing unused qubits and handling small inputs}\label{app:exceptions}

First test whether any arity-zero term is the scalar one. If so, its
extension is identity, hence $\lambda_{\min}(\Hin)\ge1$. Output a single
identity check of weight one on one qubit. In the absence of such a term,
all scalar terms are zero. If $J=0$ output one zero check of weight one on
one qubit. These two cases also cover $k=0$.

Otherwise let $r_0<\cdots<r_{a-1}$ be all distinct wire identifiers used
by positive-arity terms. Replace identifier $r_j$ by $j$ without changing
operand order. After a permutation of the input tensor factors we have
\[
                       \Hin=\Hact\otimes\id_{\mathrm{unused}} .
\]
Indeed each local extension has this form, and all removed summands were
zero. Tensoring with identity repeats eigenvalues without changing the
minimum. We keep the original $M$ in the definition of $u$. In particular,
removing a large number of scalar zeros does not improve the density
used in the theorem.

For $N\le4b$ put the $a$ active qubits and a selector of
$\iota=\ceil{\log_2 J}$ bits in one site of dimension $2^{a+\iota}$.
Give weight $1/2$ to each of two projectors:
\[
 (\id-\ket{+_\iota}\bra{+_\iota})\otimes\id,\qquad
 \sum_{j=0}^{J-1}\ket j\bra j\otimes h_j .
\]
Here $h_j$ indexes the reindexed positive-arity list starting at zero.
Unused selector values see the zero projector. If $J=1$, the selector
space is one-dimensional and the first check is zero. Passing the first
check forces the vector to be $\ket{+_\iota}\otimes\chi$. Passing the
second then forces $h_j\chi=0$ for every $j$, because all selector
amplitudes are nonzero. Conversely every common zero gives such a vector.
Thus completeness is exact, and positive input energy makes it impossible
for a unit vector to pass both checks. Its violated weight is then at
least $1/2$.

\subsection{Proof of Proposition~\ref{prop:resources}}\label{app:resources}

Let $L=\log n\ge1$. Since $n\ge3$,
\[
 L\le h=\bits(n+2)\le1+\log_2(n+2)\le 2+\log_2 n\le4L.
\]
If $p=1$ then $\ell=16$; otherwise $4p\le(\log_2 h)/4$.
Consequently
\[
  \ell\le\max(16,h^{1/4}),\quad
  \ell^2\le256L,\quad \ell\le16L,\quad d=1+\log_2\ell\le17L.
\]
Since at most $\Delta+1$ terms contain a given qubit,
$J\le(\Delta+1)n$. Using $\log_2(\Delta+1)\le\Delta$ gives
$\iota\le(\Delta+5)L$ for $J>0$.

In the main case $N\le4a\le4n$ and $N\le bV\le4N$, by
\S\ref{app:intact}. Thus $V\le16n/b\le10n$ and
$\beta\le1+\log_2(16n)\le8L$. The degree and weights were counted in
\S\ref{app:blocks}.

\Needspace{8\baselineskip}
With $b\le(k+2)\ell$, equation~\eqref{eq:dimension} gives
\begin{align*}
 \log q
 &\le \iota+k\ell+(k+2)(\beta\ell+d\ell^2)\\
 &\le(\Delta+5+16k)L+(k+2)(128+17\cdot256)L^2\\
 &\le\bigl[5000(k+2)+\Delta+5\bigr]L^2 .
\end{align*}
Here we used $\log 2\le1$ in converting a bit count to a natural logarithm.
In the small case $a\le N\le4b\le64(k+2)L$, so
$\log q\le a+\iota$ satisfies the same bound. The two checks overlap
only each other. The scalar outputs have dimension two, one site and a
single check. This proves all the resource bounds.\qed

\Needspace{10\baselineskip}
\subsection{The binary description}\label{app:wire}

For $r\ge0$, prepend $\bits(r+1)-1$ zeroes to the binary expansion of
$r+1$, most significant bit first. Call the result $\gamma(r)$. If the
reader counts $j$ leading zeroes, the next $j+1$ bits give $r+1$ and
fix the boundary of the next field. In particular, $\gamma(0)=1$.

\subsubsection*{Input}
Write $\gamma(n)\gamma(M)$ followed by the $M$ rows in order. A row
of arity $h$ with wire identifiers $i_j$ and literal word $w$ is
\[
     \gamma(h)\,\gamma(i_1)\cdots\gamma(i_h)\,\gamma(|w|)\,w .
\]
Wire identifiers lie in $[n]$. For $h=0$ the word is a single bit, the
scalar itself. For $h>0$ the recognizer of $\Gamma$ must return the single
bit $1$ on $1^h0w$. The word then denotes a projector on the $h$ ordered ports.

\subsubsection*{Output}
An integer is serialized by $\gamma$. A list is serialized as its length
followed by its elements, recursively. Write version $1$, a mode in $[4]$
and a list of blocks; a block is a list of rows, and a row a list of
nonnegative integers. Modes $3$ and $2$ have no blocks and specify
respectively the identity and zero outputs. Modes $0$ (host) and $1$
(small) have seven blocks. In the following table square brackets denote
rows, not concatenations of unframed bits.

\smallskip
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
Block & Rows in the host case \\
\midrule
Header & One row $[n,k,a,J,p]$.\\
Names & One singleton row per active wire identifier, in increasing order.\\
Terms & One row $[h,i'_1,\ldots,i'_h,\operatorname{pack}(w)]$ per positive-arity
occurrence, in input order. The primes are ranks in the names list.\\
Field & One row $[d,\mu,1,\ldots,\ell]$, with $\mu$ the selected modulus mask.\\
Walks & $[r,w,\pi_w(r)]$ for $r\in[N]$, $w\in[\ell]$.\\
Arcs & $[v,j,v']$ for $v\in[V]$, $j\in[8]$, with endpoint $v'$.\\
Checks & At each $v$, row $[0,v]$, then $[1,v,j,v']$ for all eight labels,
then $[2,v],[3,v],[4,v]$.\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip

Enumeration is in increasing order, with the leftmost index outermost.
The check codes denote rotation, swap, address, selector and readout
respectively. The small case has the same first three blocks, empty field,
walk and arc blocks, and exactly $[3,0],[4,0]$ in the last block.
The integer $\operatorname{pack}(w)$ has binary spelling $1w$. Removing
the first one recovers every bit, including leading zeroes and the empty word.

\subsubsection*{Parsing and interpretation}
The parser reads two integers and three levels of counted lists. It rejects
truncation, impossible counts, a wrong version, an unknown mode or trailing
bits. Each item occupies at least one bit, so a valid count fits within
the remaining bit length. By induction on the count at each successive level,
the reader stops precisely at the end of the list. Thus the outermost list
leaves no trailing bits on a generated output.

\Needspace{8\baselineskip}
The interpreter checks the shape required by the mode. In nonscalar modes
it checks positive $a,J$, the row counts, the schedule, sorted distinct
names below $n$, positive arities at most $k$, legal ordered distinct
ranks, a positive packed word, acceptance by $\Gamma$, and use of every
active rank. It reconstructs the local terms with their given meanings.
It computes $s,N,b$ and selects the required side of $N\le4b$. In the
large case it recomputes the least modulus, geometry and tables and
compares them entry by entry with the supplied blocks. In the small case
it checks the empty blocks and the two check rows. Thus on the listed
data it yields exactly the matrices of Appendix~\ref{app:checks} or
\S\ref{app:exceptions}, with their specified weights. The generator copies
each literal; its interpretation in $\Gamma$ supplies the projector.

\subsection{Proof of Proposition~\ref{prop:generator}: the two passes}\label{app:generator}

Fix $k$. We describe the two passes on valid inputs first.
Section~\ref{app:clock} bounds their cost on all strings.

\subsubsection*{First pass}
Read $n,M$, remember the position of the first row and start with an
empty sorted array, count $J=0$ and flag zero. In a positive-arity row
increment $J$ and insert each wire if absent. To insert, scan for equality
and for the first larger element. If absent, shift the suffix one place
to the right from high to low, then put the wire in the gap. This preserves
the sorted distinct list of identifiers seen so far. Read a literal by
starting an accumulator at one and replacing it by twice its value plus
each successive bit. After any prefix the accumulator has exactly that
prefix following its leading one. On an empty tuple, set the flag if this
value is three. Thus after any number of rows the array is the active set
of that prefix in sorted order, the count is its positive-arity count,
and the flag records precisely whether a scalar identity occurred.

If the final flag is set, emit mode $3$ and the empty block list. Otherwise
if $J=0$ emit mode $2$ and the empty list. In the remaining cases the array
has length $a>0$. Compute the schedule using binary lengths and integer
division, then $s,N,b$. Select mode $1$ for $N\le4b$ and mode $0$ otherwise.
For the host, compute $t$ by taking the ceiling square root of
$\floor{(N+b-1)/b}$, equal to $\ceil{\sqrt{N/b}}$ since an integer square
is at least $N/b$ exactly when it is at least $\ceil{N/b}$.

\subsubsection*{Second pass}
Emit the version, mode, seven-block count, header and names as specified in
\S\ref{app:wire}. Write the count $J$ and rewind to the saved position.
Reread all $M$ rows, consuming but not emitting scalar rows. For arity
$h>0$ write the row length $h+2$, the arity, the unique rank of each wire
found by scanning the completed array, and the packed literal. This
preserves the original order of both occurrences and operands. Every rank
occurs because the array was constructed from precisely these wires.

For mode $1$ append the prescribed four final blocks and halt. For mode
$0$ use the search of \S\ref{app:field}, testing candidates in increasing
order and retaining the first success. Emit the field row and enumerate
the walks by source and word, extracting the digits of each word by
division by $16^j$ and reduction modulo $16$, for $j=p-1,\ldots,0$.
After each digit the running index is the endpoint of that prefix.
For example, the inverse horizontal shear with shift $j\in\{0,1\}$ on
a square of side $m$ uses $(x+2m-2y-j)\bmod m$, with no negative
intermediate value. For arcs and checks use the same moves modulo $t$.
The counts $N\ell,8V,12V$ and the rows thus agree with the interpreter.

\subsection{The bit-work clock}\label{app:clock}

The program is a fixed finite instruction list with four natural-number
registers, initially zero, a read-only indexed bit string, a zero-initialized
bit heap and a write-only output. Instructions can halt, clear or copy
a register, increment, halve with truncation, double, branch on zero or
oddness, read input (returning $2$ out of range), read or write a heap bit,
or emit a low bit. Branch targets are fixed instruction indices.

\Needspace{9\baselineskip}
For input length $X$, put $B(v)=1+\bits(v)$. If the current program
counter is $c$, the registers are $r_j$, the heap's set addresses are $S$,
and $Y$ bits have been emitted, the charge for one instruction, including
halt, is $(W+1)^2$, where
\[
 W=32+X+Y+B(c)+\sum_{j=0}^3 B(r_j)
    +\sum_{h\in S}(1+B(h))+\sum_{\text{instructions }i}(8+B(\mathrm{target}_i)).
\]
A polynomial clock supplies $C(X+1)^D$ units for fixed integers $C>0$ and $D\ge0$.
We must bound the charge, not merely count high-level arithmetic operations.

\subsubsection*{Loop and width bounds}
Measure $X$ by scanning to the first end marker. Guard the computation by
the word width
\[
              W_0=2^{\bits(k)+7}\,2^{\bits(X)} .
\]
It lies between $128(k+1)(X+1)$ and $2^{\bits(k)+8}(X+1)$.
Restrict stored numbers to $W_0$ bits and dynamic indices and counted loop
bounds to values at most $W_0$. Stop on a failed guard or truncated
read, including an incomplete $\gamma$ code. Check $M\le X$, each input
arity at most $\min(k,X)$, and each literal length at most $X$. Do not
allow more than $X$ active entries. A literal or identifier of large
numerical value is handled as a word, never as an iteration count.

We check that these bounds suffice on valid inputs. Every occurrence and
wire identifier consumes at least one bit, so $M,a,J\le X$ and the array
has room for every insertion. The packed word uses at most $X+1$ bits.
Although $n$ may be exponentially large, $\bits(n+1)\le X$, hence
$h=\bits(n+2)\le X+1$. The schedule gives
\[
 \ell\le\max(16,h)\le16(X+1),\quad
 2^d=2\ell,\quad b\le16(k+1)(X+1),\quad N\le4X,\quad V\le16X
\]
in the host case. The candidate search has $2^d$ iterations; its inner
trial divisors number less than $2^d$. Long division examines at most
$d+1$ positions per trial. Computing a power of two by doubling needs
only its exponent as a count. The walk table uses \emph{nested} loops
of lengths $N,\ell$; the product $N\ell$ is written as an integer, not
used as a loop count. Likewise the arc and check loops use vertices and
individual labels. Thus every counted loop fits.

For the width check, the largest table counts are at most $192(X+1)^2$.
During division a shifted divisor has degree at most $d$, so all candidate
and remainder masks are below $2^{d+1}=4\ell$. Grid arithmetic uses
squares, offsets, ranks and the numerator $N+b-1$. These numbers and
all other table and geometry intermediates apart from $n$, $n+1$, $n+2$,
packed literals and wire identifiers are bounded by $512(k+1)^2(X+1)^2$: the affine
coordinate before reduction is at most three times the side plus one,
and a row-major index is below the grid size. Even this coarse bound
has binary length below $W_0$ (use $\log_2 y\le y$ for $y\ge1$).
The remaining input quantities fit in $X+2$ bits. No validity case
requires enumerating the $n$ input positions or the $2^\sigma$ selectors.

\subsubsection*{A polynomial implementation}
We simulate the two passes on a work tape and then on four registers.
Each of the fixed number of scalar variables, each loop counter and each of at most
$W_0+1$ array cells uses at most $W_0$ bits. Use lengths or end markers
to distinguish a word from unused storage. Evaluate an assignment in
temporary space before the width guard. Addition and comparison use a
carry or a borrow; multiplication adds shifted copies, using at most
$2W_0+1$ bits. To divide, scan the dividend from the high bit, appending
one bit to the remainder and subtracting the divisor if possible. Before
each append the remainder is below the divisor, so one subtraction and
one quotient bit suffice. A zero divisor can cause an early stop. To find
a ceiling square root, binary search for the first integer whose square is
at least the operand, halving the search interval at every step. These
operations take polynomially many bit operations, including their
temporary storage. An indexed bit beyond a stored word is zero; compare
the index with the width before scanning. Binary lengths, exclusive-or,
the field search and the prefix codes need only the same operations.

For arbitrary input, the guards also apply before loops on parsed
integers. A $\gamma$ read cannot consume more than the input plus an
end marker. The program has fixed nesting depth, so induction on its
syntax bounds its command count by a polynomial: add the bounds for
a sequence, take their maximum plus the test for a branch, and multiply
the body bound plus counter costs by at most $W_0+1$ for a loop.
Each write emits at most $2W_0+1$ bits per integer. Consequently the
workspace, output length and bit operations are polynomial on every
string, including one on which a guard stops the program.

For a direct reduction to four registers, use a work tape containing the
input and these delimited binary words. It has polynomial length. A scan
to a named field, a move of one bit, an insertion by shifting a suffix
and an indexed access by scanning with a binary counter each cost at most
polynomial time even on one tape: one may return to the counter after
every tape step across the data. Thus implementing each of the polynomially
many bit operations by such scans gives a polynomial tape time $T(X)$.
The output can be emitted as it is produced.

Keep the symbol under the head in finite control and the tape to its
left and right in two register stacks, nearest symbol at the low end.
Use a fixed number of bits per symbol and an initial one as bottom marker.
Push by doubling and optionally incrementing for each bit in high-to-low
order. Pop by testing parity and halving for each bit. If the first halving
leaves zero, the stack was its marker: restore it and read a blank. Thus
one push and one pop implement a head move in a bounded number of
instructions. The other registers hold an input counter and scratch: copy the
input onto one stack until the first symbol $2$, reverse it onto the
other and pop the initial head symbol. A cleared scratch register supplies
an unconditional jump by a zero test. A fixed alphabet and finite control
give a finite instruction list.

There are $O(X+T(X)+1)$ instructions, stack bits and output bits, and
this simulation needs no heap. Hence $W=O(X+T(X)+1)$. Charging $(W+1)^2$
per instruction gives a total of $O((X+T(X)+1)^3)$, bounded by some
$C(X+1)^D$. This proves Proposition~\ref{prop:generator}.\qed

\subsubsection*{Relation to the implementation}
The formal proof implements the same two passes and serialized output
directly with heap cells, counted loops and arithmetic routines, rather
than the last tape simulation. It verifies the clock on all strings and
the exact stream on valid inputs.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}